\documentclass[10pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,array}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Explicit asymptotic bounds for the order of anticoherent spin states},pdfauthor={},
pdfsubject={Largest order of anticoherence of a pure spin state}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}\newcommand{\ii}{\mathrm i}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ket}[1]{|#1\rangle}\newcommand{\bra}[1]{\langle #1|}
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\V}{\mathcal V}\newcommand{\Y}{\mathcal Y}\newcommand{\B}{\mathcal B}
\newcommand{\F}[3]{{}_1F_1(#1;#2;#3)}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Explicit asymptotic bounds for the order\\[2pt] of anticoherent spin states\par}
\end{center}
\begin{abstract}
A pure state of spin $N/2$ is anticoherent to order $t$ if its spin moments of orders $1,\dots,t$ do not depend on
the direction. Let $t(N)$ be the largest order. We prove
\[
 \tfrac{\sqrt3}2\le\liminf_{N\to\infty}\frac{t(N)}{\sqrt N}\le\limsup_{N\to\infty}\frac{t(N)}{\sqrt N}<1.905 .
\]
So for large $t$ states of order $t$ exist whenever $N\ge(\frac43+\varepsilon)\,t^2$, and there are none if $N\le0.2755\,t^2$. The best
lower constant so far was $\frac1{16}$. The states in the proof are superpositions of basis levels at equally spaced angles. Near the poles these are the levels $3j(j-1)$. Sums over
such rings of levels can be evaluated exactly, which controls the linearized equations, and a contraction removes the remaining error. The upper bound is the linear program for
circle packings with an explicit polynomial. Numerical work suggests that $t(N)\sim\sqrt{2N}$. We explain why both methods stop earlier. Both bounds are formalized in Lean.
\end{abstract}

\sect{Results}

Let $\V_N$ be the representation of spin $N/2$ with orthonormal basis $\ket a$, $0\le a\le N$, and $J_z\ket a=(a-N/2)\ket a$. A unit vector $\psi$ is anticoherent to order $t$ \cite{z} if
$\bra\psi(\mathbf n\cdot\mathbf J)^k\ket\psi$ does not depend on $\mathbf n\in S^2$ for $1\le k\le t$. Let $t(N)$ be the largest order of a pure state in $\V_N$. In \cite{sq} it was shown that
\[
 \frac{\sqrt N}{16}-1<t(N)\le\sqrt{4N+1}-2\qquad(N\ge1),\qquad\limsup_{N\to\infty}\frac{t(N)}{\sqrt N}\le\frac{j_{1,1}}2=1.9158\dots,
\]
where $j_{1,1}$ is the first positive zero of $J_1$. Here we improve the constants for large $N$.

\begin{theorem}\label{main}
$\displaystyle\liminf_{N\to\infty}\frac{t(N)}{\sqrt N}\ge\frac{\sqrt3}2=0.8660\dots$ and
$\displaystyle\limsup_{N\to\infty}\frac{t(N)}{\sqrt N}<1.905$.
\end{theorem}

In other words, for every $b>\frac43$ there is $t_0$ such that for $t\ge t_0$ and every $N\ge b\,t^2$ there is a pure state of spin $N/2$ and order $t$. For large $t$ there is none with $N\le0.2755\,t^2$.

Counting parameters suggests the constant $\sqrt2$, that is, $N\approx t^2/2$. Order $t$ means $t(t+2)$ real equations, and a state has $2N$ real parameters, three of which are rotations. Searches agree with this \cite{bdgm,dm,mwg},
see also Section~\ref{num}. For spherical $t$-designs with $N$ points on $S^2$ the situation is similar. Hardin and Sloane conjectured $N\approx t^2/2$. Gorbachev \cite{go} proved $N\ge(0.275+o(1))t^2$, improving the constant $4/j_{1,1}^2=0.2724$ of Yudin \cite{yu}, and
Xu and Xu \cite{xx} showed in December 2026 that designs exist for all $N\ge(\frac4{\pi\sqrt3}+o(1))t^2=(0.7351+o(1))t^2$. Their proof places lattice points on patches of the sphere. For states this is not possible in the same way, because the parts of a superposition
interfere at the edges of the patches. We know of no earlier explicit constant for states other than the one in \cite{sq}. Results on spin codes and permutation-invariant codes \cite{gross,kt,vm,zc,barg} concern orders of magnitude, or subspaces of dimension at least two with weaker conditions.

\subsection*{Idea of the proof}
A superposition $\psi=\sum_j\sqrt{w_j}\,\ket{a_j}$ has order $t$ if the levels satisfy $a_{j+1}-a_j>t$ and the $w_j$ are the weights of a quadrature formula of degree $t$ for the uniform distribution on $\{0,\dots,N\}$. Both conditions together force $N$ to be at least of order $t^3$. However, an operator of degree $t$
can change the level near the latitude $\theta$ effectively only by $t\sin\theta$. So we may take rings of levels at equally spaced angles $\theta_j$. If $h$ is the spacing, the level changes by about $\frac N2h\sin\theta$ from one ring to the next. To invert the linearized equations we need two things.
Rows of the matrices should meet only one ring, which requires $\frac N2h>2t$. And functions of degree $t$ have to be determined by their values on the rings, which requires $h<\pi/t$. Together this gives $N>\frac4\pi t^2$. Near the poles the levels are integers of moderate size, and the rings interact. There we need exact formulas.
We choose $h\approx\sqrt{12/N}$. Then the levels near the poles are $0,6,18,36,60,\dots$, exactly at equally spaced angles in a suitable parametrization, and the first condition becomes $N>\frac43t^2$.

Section~\ref{crit} contains the criterion. Sections~\ref{mat}--\ref{fin} prove the lower bound, and Section~\ref{upper} proves the upper bound. Section~\ref{num} reports numerical evidence and discusses the exact constant.

\sect{A criterion}\label{crit}

Let $\Pi_t$ be the space of real polynomials of degree at most $t$ on $S^2$ with the norm of $L^2(\sigma)$, where $\sigma$ is the invariant probability measure. Let $\ket x$ be the coherent states and $Y_f=(N+1)\int f(x)\ket x\bra x\dd\sigma(x)$. For $f=\sum_kf_k$ with $f_k$ harmonic of degree $k$
\begin{equation}\label{ck}
 \frac{\tr Y_f^2}{N+1}=\sum_kc_k\norm{f_k}_2^2,\qquad c_k=c_k^{(N)}=\frac{N!\,(N+1)!}{(N-k)!\,(N+k+1)!}=\prod_{i=1}^k\frac{N+1-i}{N+1+i},
\end{equation}
and $\Y_t=\{Y_f:f\in\Pi_t\}$ is the space of Hermitian operators of tensor rank at most $t$ \cite[Lemma 2.1]{sq}. For $Y\in\Y_t$ put $\abs Y^2=\tr Y^2/(N+1)$. A unit vector $\psi$ has order $t$ if and only if $\bra\psi Y\ket\psi=\tr Y/(N+1)$ for all $Y\in\Y_t$.

\begin{lemma}\label{criterion}
Let $\psi\in\V_N$ be a unit vector and let $\kappa,\varepsilon>0$ be such that for all $Y\in\Y_t$
\[
 \norm{Y\psi}^2\ge\kappa\abs Y^2,\qquad\Bigl|\bra\psi Y\ket\psi-\frac{\tr Y}{N+1}\Bigr|\le\varepsilon\abs Y .
\]
If $(t+1)\varepsilon<c_t\kappa$, there is a state of order $t$ in $\V_N$.
\end{lemma}
\begin{proof}
Consider $\V_N$ as a real Hilbert space $H$ with the product $\operatorname{Re}\langle\cdot,\cdot\rangle$ and define $L:H\to\Pi_t$, $e\in\Pi_t$ and $Q(\delta)\in\Pi_t$ by
\[
 (L\delta,f)=2\operatorname{Re}\langle Y_f\psi,\delta\rangle,\qquad(e,f)=\bra\psi Y_f\ket\psi-\int f\dd\sigma,\qquad(Q(\delta),f)=\bra\delta Y_f\ket\delta .
\]
Then $\norm{L^*f}^2=4\norm{Y_f\psi}^2\ge4\kappa'\norm f_2^2$ with $\kappa'=c_t\kappa$, by \eqref{ck}. So $R=L^*(LL^*)^{-1}$ is a right inverse of $L$ with $\norm R\le\frac12\kappa'^{-1/2}$. Moreover $\norm e\le\varepsilon$, and
$\norm{Q(\delta)-Q(\delta')}\le(t+1)\norm{\delta-\delta'}\norm{\delta+\delta'}$, because $\norm{Y_f}\le\norm f_\infty\le(t+1)\norm f_2$. Let $\varrho_0=\kappa'^{1/2}/(t+1)$. The map $\delta\mapsto-R(e+Q(\delta))$ sends the ball of radius $\varrho$ into the ball of radius
$\frac12\kappa'^{-1/2}(\varepsilon+(t+1)\varrho^2)$, and for $\varrho=\varrho_0$ this is less than $\varrho_0$. So for some $\varrho<\varrho_0$ the ball of radius $\varrho$ is mapped into itself, with Lipschitz constant at most $\varrho/\varrho_0<1$. The fixed point satisfies $e+L\delta+Q(\delta)=0$, that is,
$\bra{\psi+\delta}Y_f\ket{\psi+\delta}=\int f\dd\sigma$ for all $f\in\Pi_t$. For $f=1$ this says that $\psi+\delta$ is a unit vector.
\end{proof}

\sect{Matrix elements}\label{mat}

Write $(x)_k=x(x+1)\cdots(x+k-1)$. For $q\ge0$ and $Y\in\Y_t$ let $F_q(a)=\bra{a+q}Y\ket a$, $0\le a\le N-q$, and $F_q(a)=0$ for all other integers. With $\norm{F_q}^2=\sum_a\abs{F_q(a)}^2$
\begin{equation}\label{nY}
 (N+1)\abs Y^2=\norm{F_0}^2+2\sum_{q=1}^t\norm{F_q}^2 .
\end{equation}
Let $v_L(a)=\bra{a+q}E_{L,q}\ket a$ for the unit tensor operators $E_{L,q}$ with real entries. Then $F_q=\sum_{L=q}^tx_Lv_L$ and $\norm{F_q}=\norm x$. The Clebsch--Gordan coefficients are Hahn polynomials \cite{kls}. Explicitly
\begin{gather}\label{hahn}
 v_L(a)^2=v_L(0)^2\,\frac{(a+1)_q\,(N-q-a+1)_q}{q!\,(N-q+1)_q}\,Q_L(a)^2,\qquad Q_L(a)=\sum_{k=0}^{L-q}\frac{(q-L)_k(q+L+1)_k(-a)_k}{(q+1)_k(q-N)_k\,k!},\\
 v_L(0)^2=\frac{2L+1}{N+1}\,c_L\,\frac{(L+q)!\,(N-q)!}{(L-q)!\,N!\,q!}.\notag
\end{gather}
We use \eqref{hahn} for complex $a$. Then $\abs{F_q(a)}^2$ extends to a polynomial $H(a)$ of degree at most $2t$. It vanishes at the integers in $[-q,-1]$ and $[N-q+1,N]$, and $\abs{H(a)}\le k_q(a)\norm{F_q}^2$ with
\[
 k_q(a)=\Bigl|\frac{(a+1)_q(N-q-a+1)_q}{q!\,(N-q+1)_q}\Bigr|\sum_{L=q}^tv_L(0)^2\abs{Q_L(a)}^2 .
\]
Reflection gives $H(N-q-a)=\abs{\sum_L(-1)^{L-q}x_Lv_L(a)}^2$ for integers $a$. For fixed $c$ let
\[
 \kappa_q(a)=\frac{\abs{(a+1)_q}}{q!^2}\int_0^{c^2}x^qe^{-x}\abs{\F{-a}{q+1}x}^2\dd x .
\]

\begin{lemma}\label{limit}
Let $N\to\infty$ and $t^2/N\to c^2\in(0,1)$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] For fixed $q$ we have $k_q(a)\to\kappa_q(a)$ uniformly on compact subsets of $\C$.
\item[(b)] For every $A$ the numbers $k_q(a)$ and $k_q(a-q)$ tend to $0$ as $q\to\infty$, uniformly for $\abs a\le A$ and $N\ge N_0(A)$.
\item[(c)] There is a constant $C$ with $\abs{H(a)}\le C\norm{F_q}^2\bigl(\sqrt{\abs a/N}+\sqrt{1+\abs a/N}\bigr)^{4t}$ for all $q$ and all $a\in\C$, and the same bound holds for $H(N-a)$. The right side is at most $C\norm{F_q}^2e^{4\sqrt{\abs a}}$. The numbers $k_q(a)$ satisfy the same bounds with $2C$ in place of $C\norm{F_q}^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $x=L^2/N$. For fixed $q$ and $k$ the quotient of the first two factors in $Q_L$ and $(q-N)_k$ tends to $x^k$, and $v_L(0)^2=\frac{2L+1}N\bigl(\frac{x^q}{q!}e^{-x}+o(1)\bigr)$. The terms of $Q_L(a)$ are bounded by those of
$\F{A}{q+1}{x'}$ with $x'=\frac{t(t+1)}{N-t}$ for $\abs a\le A$. This gives (a), since the sum over $L$ is a Riemann sum. For (b) use the same bound, the inequality $v_L(0)^2\le\frac{2L+1}{N+1}\frac{x'^q}{q!}$ and, for $a-q$ in place of $a$, the bounds $\abs{(a-q+1)_q}\le(A)_q$ and $\abs{(q-a)_k}\le(A+q)_k$. The factor
$(N-a+1)_q/(N-q+1)_q$ stays bounded for $q\le t$. So $k_q\le C_A\,(A+1)_q\,x'^q/q!^2$.

For (c) note that $0\le H\le\norm{F_q}^2$ at all integers in $[0,N]$. By the theorem of Coppersmith and Rivlin \cite{cr} a polynomial of degree $m$ with this property is bounded by $C_1e^{C_2m^2/N}\norm{F_q}^2$ on $[0,N]$, and $m^2/N\le4t^2/N$ is bounded. Outside the interval we use the inequality of Bernstein and Walsh. With $z=1-2a/N$ it gives the factor
$\abs{z+\sqrt{z^2-1}}^{2t}\le(\sqrt{\abs a/N}+\sqrt{1+\abs a/N})^{4t}\le\exp(4t\sqrt{\abs a/N})$, and $t\le\sqrt N$. The last claim follows, since for real $x$ the form $\abs{H(a)}$ is the sum of the squares of two linear forms in $x$ and has trace $k_q(a)$.
\end{proof}

\begin{lemma}\label{planar}
Let $c^2\le\frac34$ and put $\B_q(\kappa)=\int_0^{3/4}I_q\bigl(2\sqrt{\kappa x}\bigr)^2\dd x$ with the modified Bessel function $I_q$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] Let $n\ge0$ and $q\ge1$ be integers, $\nu=n+\frac{q+1}2-\frac3{16}$ and $\tau^2=1-3\nu/q^2\ge0$. Then
\begin{equation}\label{leak}
 \kappa_q(n)\le e^{3q/(16\nu)}\,\frac q{4\pi\nu}\int_\tau^1e^{-2q(\artanh s-s)}\dd s .
\end{equation}
\item[(b)] $\kappa_q(-s-q)\le\B_q(s+\frac q2-\frac5{16})$ for $s\ge\frac12$, and $\kappa_q(-s)\le\B_q(s-\frac q2-\frac5{16})$ for $s\ge q\ge1$.
\item[(c)] $\kappa_q(-\frac12+\ii y)$ and $\kappa_q(-\frac12-q+\ii y)$ are at most $\B_q(\abs y+\frac q2+\frac3{16})$ for real $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $a$ be real, $D(x)=x^{q/2}e^{-x/2}\F{-a}{q+1}x$ and $y=\log x$. By Kummer's equation $D_{yy}=GD$ with $G=\frac{q^2}4-\nu_ax+\frac{x^2}4$, $\nu_a=a+\frac{q+1}2$. While $G>0$, $D$ is positive and $S=D_y/D$ satisfies $S_y=G-S^2$ and $S\to\frac q2$ as $y\to-\infty$.
If $\tilde S_y\ge\tilde G-\tilde S^2$ with $\tilde G\ge G$ and the same limit, then $(\tilde S-S)\exp\int(\tilde S+S)\dd y$ is nondecreasing and tends to $0$ at $-\infty$. So $S\le\tilde S$.

(a) Since $\frac{x^2}4\le\frac3{16}x$, we can take $\tilde G=\frac{q^2}4-\nu x$, which is positive, decreasing and concave as a function of $y$ for $x<c^2$. Let $u=-\tilde G_y/(4\tilde G)$ and $\tilde S=\tilde G^{1/2}+u$. Then $\tilde S_y-\tilde G+\tilde S^2=u^2+u_y\ge0$. Put $\tilde G^{1/2}=\frac q2\tau(x)$. Integration gives
\[
 D(x)^2\le\frac{x^q}{\tau}\exp\Bigl(2q\Bigl(\tau-1-\log\frac{1+\tau}2\Bigr)\Bigr)\quad\text{and}\quad x=\frac{q^2}{4\nu}(1-\tau^2).
\]
In $\kappa_q(n)$ this is multiplied by $(n+q)!/(n!\,q!^2)$. By the inequality between the means $(n+q)!/n!\le(n+\frac{q+1}2)^q\le\nu^qe^{3q/(16\nu)}$, and by Stirling's formula $q!^2\ge2\pi q\,(q/e)^{2q}$. So the integrand of $\kappa_q(n)$ is at most $e^{3q/(16\nu)}(2\pi q\tau)^{-1}e^{-2q(\artanh\tau-\tau)}$, and $\dd x=-\frac{q^2}{2\nu}\tau\dd\tau$.

(b) For $a=-s-q$ we have $G\le\frac{q^2}4+\kappa x$ with $\kappa=s+\frac{q-1}2+\frac3{16}$, and $I_q(2\sqrt{\kappa x})$ solves the equation with this potential. So $D(x)/I_q(2\sqrt{\kappa x})$ is at most its limit $q!\,\kappa^{-q/2}$ at $x=0$, and $(s)_q\le(s+\frac{q-1}2)^q\le\kappa^q$.
For $a=-s$ take $\kappa=s-\frac{q+1}2+\frac3{16}$ and use $\abs{(1-s)_q}=\prod_{i=1}^q(s-i)\le(s-\frac{q+1}2)^q$.

(c) Let $s=\frac12+\abs y$. In both cases the absolute values of the Pochhammer factor and of the terms of ${}_1F_1$ are at most those for $\kappa_q(-s-q)$.
\end{proof}

The next lemma says that matrix elements of degree $t$ are small if the level changes by more than $t\sin\theta$.

\begin{lemma}\label{decay}
For every $\eta\in(0,1)$ there are $\lambda,K>0$ such that the following holds for $t\le\sqrt N$. Let $0\le a\le N-q$, $b=(a+\frac q2)/N$ and $S=2\sqrt{b(1-b)}$. If $q\ge(1+\eta)\,tS$ and $tS\ge K$, then $k_q(a)\le e^{-\lambda tS}$.
\end{lemma}
\begin{proof}
For $t\le M\le N$ let $\mathcal T$ be the partial trace from $N$ to $M$ of the spins $\frac12$. It maps $\ket x\bra x$ to $\ket x\bra x$. So by \eqref{ck} it multiplies the norms of operators of rank $L$ by $\alpha_L$ with $\alpha_L^2=(N+1)c_L^{(M)}/((M+1)c_L^{(N)})$, which decreases in $L$. Let $X=\ket{a+q}\bra a$ and let $X_{\le t}$ be its part of rank at most $t$. Then
$k_q(a)=\norm{X_{\le t}}^2\le\alpha_t^{-2}\norm{\mathcal TX}^2$. The state $\ket a$ is a superposition of products $\ket k\ket{a-k}$ with hypergeometric probabilities. Hence $\norm{\mathcal TX}^2=P(K'-K=q)$, where $K'$ and $K$ are independent and count the marked elements in samples of size $M$ from $N$ elements of which $a+q$ and $a$ are marked.
By Hoeffding \cite{ho} the moment generating functions are at most those of the binomial distributions. For $\lambda\in(0,1)$ this gives
\[
 k_q(a)\le\frac{1}{c_t^{(M)}}\exp\bigl(-\lambda q+M\,g(\tfrac{a+q}N,\lambda)+M\,g(\tfrac aN,-\lambda)\bigr),\qquad g(x,\lambda)=\log\bigl(1+x(e^\lambda-1)\bigr).
\]
The second derivative of $g$ in $\lambda$ is at most $x(1-x)e^{\abs\lambda}$. So the two terms with $g$ add up to at most $\lambda q/N+\lambda^2e^\lambda S^2/4$. Also $\log(1/c^{(M)}_t)\le\frac{t(t+1)}{M+1}\bigl(1-\frac{t^2}{M^2}\bigr)^{-1}$. Let $M=\lceil2t/(\lambda S)\rceil$. Then $M/N\le\eta/8$ if $K$ is large compared with $1/(\lambda\eta)$, and the exponent is at most
$-\lambda tS\bigl((1+\eta)(1-\frac\eta8)-\frac12e^\lambda-\frac12(1-\frac{\lambda^2}4)^{-1}\bigr)+2$. For small $\lambda$ the bracket is at least $\frac\eta2$. This proves the claim with a smaller $\lambda$.
\end{proof}

\sect{Rings of levels}\label{ring}

Let $N$ be large, $n=\lfloor\pi\sqrt{N/12}+\frac12\rfloor$, $h=\pi/n$ and $\theta_j=(j-\frac12)h$ for $1\le j\le n$. Define $\gamma$ by $\gamma=(N+2\gamma)\sin^2\frac h4$ and put
\begin{equation}\label{xj}
 x_j=(N+2\gamma)\sin^2\tfrac{\theta_j}2-\gamma,\qquad\lambda_j=\tfrac h2\sin\theta_j .
\end{equation}
Then $x_1=0$ and $x_{n+1-j}=N-x_j$. Since $Nh^2\to12$, we have $\gamma\to\frac34$, and for fixed $j$
\[
 x_j\to3(j-\tfrac12)^2-\tfrac34=3j(j-1) .
\]
Let $a_j$ be an integer nearest to $x_j$, chosen with $a_{n+1-j}=N-a_j$ for $j\le n/2$. So for fixed $j$ and large $N$ the levels are $a_j=3j(j-1)$ and $a_{n+1-j}=N-3j(j-1)$.

We write levels as functions of an angle by $a+\gamma=(N+2\gamma)\sin^2\frac\theta2$, that is, $\cos\theta=1-\frac{2(a+\gamma)}{N+2\gamma}$. Polynomials of degree $m$ in $a$ are then even trigonometric polynomials of degree $m$ in $\theta$. The levels $a_-(v)=-\gamma-(N+2\gamma)\sinh^2\frac v2$ and $a_+(v)=N-a_-(v)$ belong to the imaginary angles with $\cos\theta=\pm\cosh v$.

\begin{lemma}\label{ringsum}
For every polynomial $p$ of degree at most $2n-2$
\[
 \sum_{j=1}^n\lambda_jp(x_j)=\frac1{N+2\gamma}\int_{-\gamma}^{N+\gamma}p(a)\dd a+\int_0^\infty\frac{\sinh v}{e^{2nv}+1}\bigl(p(a_-(v))+p(a_+(v))\bigr)\dd v .
\]
\end{lemma}
\begin{proof}
It suffices to consider $p=\sin(m\theta)/\sin\theta$ with $1\le m\le2n-1$. Both sides vanish for even $m$. For odd $m$ the left side is $\frac h2\sum_j\sin m\theta_j=\frac h2/\sin\frac{mh}2$, and the right side is $\frac1m+2\int_0^\infty\frac{\sinh mv}{e^{2nv}+1}\dd v$. These numbers are equal by the
formula $\int_0^\infty\frac{\sinh mv}{e^{2nv}+1}\dd v=\frac{\pi}{4n}/\sin\frac{\pi m}{2n}-\frac1{2m}$.
\end{proof}

We shall also use the formula of Abel and Plana. For a real polynomial $p$
\begin{equation}\label{ap}
 \sum_{a=0}^Np(a)=\int_{-1/2}^{N+1/2}p(a)\dd a-2\int_0^\infty\frac{\im\bigl(p(N+\frac12+\ii y)-p(-\frac12+\ii y)\bigr)}{e^{2\pi y}+1}\dd y .
\end{equation}

\begin{lemma}\label{weights}
For large $N$ there are weights $w_j>0$ with $\sum_jw_jp(a_j)=\frac1{N+1}\sum_{a=0}^Np(a)$ for all polynomials $p$ of degree less than $n$. For fixed $j$ the quotients $w_j/\lambda_j$ and $w_{n+1-j}/\lambda_{n+1-j}$ tend to
\begin{gather*}
 r_j=1+\frac{(-1)^j}\pi\int_0^\infty\frac{2\xi e^{-\pi\xi}}{\xi^2+u^2}\dd\xi+\frac1{6u}\Bigl(2\int_0^\infty\frac{\im\ell_j(-\frac12+\ii y)}{e^{2\pi y}+1}\dd y-\int_{-3/4}^{-1/2}\ell_j(a)\dd a\Bigr),\\
 u=j-\tfrac12,\qquad\ell_j(a)=(-1)^{j-1}\frac{2u}\pi\,\frac{\cos\bigl(\pi\sqrt{(a+\frac34)/3}\bigr)}{u^2-(a+\frac34)/3}.
\end{gather*}
For every $\varepsilon>0$ there is $J$ with $\abs{w_j/\lambda_j-1}\le\varepsilon$ for $J\le j\le n+1-J$ and all large $N$.
\end{lemma}
\begin{proof}
Let $\ell^N_j$ be the Lagrange polynomials of degree $n-1$ for the nodes $x_i$. In the variable $\theta$ the nodes are the zeros of $\cos n\theta$, and
\[
 \ell^N_j=\frac{(-1)^{j-1}\sin\theta_j\cos n\theta}{n(\cos\theta-\cos\theta_j)}=\frac{(-1)^{j-1}(N+2\gamma)\sin\theta_j}{2n}\,\frac{\cos n\theta}{x_j-a} .
\]
Put $w_j^0=\frac1{N+1}\sum_{a=0}^N\ell_j^N(a)$. Lemma~\ref{ringsum} for $p=\ell_j^N$ expresses $\lambda_j$ by an integral and the contributions of the two ends. The one of $a_-(v)$ is
$\frac{(-1)^{j-1}\sin\theta_j}{2n}\int_0^\infty\frac{e^{-nv}\sinh v}{\cosh v-\cos\theta_j}\dd v$. We compare the integral with the sum by \eqref{ap}. For $j\le n/2$ and $a=-\frac12+\ii y$ or $a\in[-\gamma,-\frac12]$ we have $\abs{\ell^N_j(a)}\le\frac Cj e^{C\sqrt{1+\abs a}}$, and the other end contributes less. Since $\lambda_j\ge C^{-1}j/N$, all
differences are at most $C\lambda_j/j^2$. So $\abs{w_j^0/\lambda_j-1}\le C/j^2$, and dominated convergence gives the limits $r_j$. The case $j>n/2$ follows by reflection.

Now we pass from $x_j$ to $a_j$. Let $\tilde\theta_j$ be the angle of $a_j$. Then $\abs{\tilde\theta_j-\theta_j}\le\omega_Nh$ with $\omega_N\le CN^{-1/10}$. In fact $\abs{\tilde\theta_j-\theta_j}/h\le C\abs{a_j-x_j}/j$ for $j\le n/2$. For $j>N^{1/5}$ this is at most $C/j$. For $j\le N^{1/5}$ we have $x_j=3j(j-1)+O(j^2N^{-1/2}+j^4N^{-1})$, hence $a_j=3j(j-1)$ and
$\abs{a_j-x_j}\le CN^{-1/10}$. Polynomials of degree less than $n$ satisfy $p(a_j)=\sum_i\ell^N_i(a_j)p(x_i)$. So we have to solve $\sum_jw_j\ell^N_i(a_j)=w^0_i$ for all $i$. For $i\ne j$ we have $\abs{\cos n\tilde\theta_j}\le\pi\omega_N$ and $\abs{\cos\tilde\theta_j-\cos\theta_i}\ge C^{-1}\sin\theta_j\abs{i-j}h$. Therefore
\[
 \sum_j\lambda_j\abs{\ell^N_i(a_j)-\delta_{ij}}\le C\omega_N\lambda_i\log n .
\]
So the system is a small perturbation of the identity in the norm $\max_j\abs{w_j}/\lambda_j$, and $w_j=w_j^0+o(\lambda_j)$ uniformly in $j$.
\end{proof}

\sect{Sums over the rings}\label{sam}

From now on let $0<c<\frac{\sqrt3}2$ and $t=\lfloor c\sqrt N\rfloor$. Since $n\sim0.9069\sqrt N$, we have $2t\le2n-2$ for large $N$, and even $n-t\ge\delta\sqrt N$ with $\delta>0$.

For $q\ge0$ and $Y\in\Y_t$ let $x=(x_L)_{q\le L\le t}$ be the coordinates of $F_q$ as in Section~\ref{mat}. For a point $a$ let $u_a$ be the vector with the components $\bigl|\frac{(a+1)_q(N-q-a+1)_q}{q!(N-q+1)_q}\bigr|^{1/2}v_L(0)Q_L(a)$, so that $\norm{u_a}^2=k_q(a)$. For a vector $u$ let $\check u$ have the components $(-1)^Lu_L$.
We consider pairs of positive semidefinite operators
\[
 \mathcal K=\int u_au_a^*\dd\mu(a),\qquad\check{\mathcal K}=\int\check u_a\check u_a^*\dd\mu(a) .
\]
They describe what happens near the two poles. The vectors $u_a$ and $\check u_a$ have norms of order one, but they are nearly orthogonal. Indeed $\langle\check u_a,u_{a'}\rangle$ is an alternating sum over $L$ of numbers $U_L$ that, for fixed $q,a,a'$, are of size $O(N^{-1/2})$ and have total variation $O(N^{-1/2})$. So it tends to $0$.

\begin{lemma}\label{ends}
Suppose that for each fixed $q$ the measures $\mu=\mu_N$ have densities or point masses that converge, that the convergence is dominated, $\norm{u_a}^2\dd\mu_N\le\dd m$ with a finite measure $m$, and that $\tr\mathcal K\to0$ as $q\to\infty$ uniformly in $N$. Then
$\norm{\mathcal K+\check{\mathcal K}}\le\tr\mathcal K+o(1)$ uniformly in $q$.
\end{lemma}
\begin{proof}
For positive operators $\norm{A+B}\le\max(\norm A,\norm B)+\norm{A^{1/2}B^{1/2}}$, and $\norm{A^{1/2}B^{1/2}}^2\le\tr AB$. Here $\tr\mathcal K\check{\mathcal K}=\iint\abs{\langle\check u_a,u_{a'}\rangle}^2\dd\mu\dd\mu$ tends to $0$ for fixed $q$ by dominated convergence. For large $q$ both traces are small.
\end{proof}

Let $W(\eta)=\dfrac{2\eta}{e^{2\pi\eta/\sqrt6}+1}$ and define numbers $\delta_q=\frac12(t^-_q+t^+_q+d_q)$ as follows. We put $d_q=4\int_0^\infty\B_q(y+\frac q2+\frac3{16})(e^{2\pi y}+1)^{-1}\dd y$. For odd $q$
\[
 t^-_q=\int_{1/2}^{3/4}\B_q(s+\tfrac q2-\tfrac5{16})\dd s+\int_0^\infty W(\eta)\B_q(\tfrac{\eta^2}2+\tfrac q2+\tfrac7{16})\dd\eta,\qquad
 t^+_q=m_q+\int_{\sqrt{2q-3/2}}^\infty W(\eta)\B_q(\tfrac{\eta^2}2-\tfrac q2+\tfrac7{16})\dd\eta ,
\]
and for even $q$ we put $t_q^-=0$ and $t_q^+=m_q$. Here $m_0=m_1=0$ and $m_q=0.15\,(\frac34)^{q+1}e^{3/4}/(q(q+1)\,q!)$ for $q\ge2$.

\begin{lemma}\label{sampling}
For $q\ge0$ and $Y\in\Y_t$ let $s_q=\frac{N+1}2\sum_j\lambda_j\bigl(\abs{F_q(a_j)}^2+\abs{F_q(a_j-q)}^2\bigr)$. Then
\[
 s_q\ge(1-o(1))\norm{F_q}^2-\langle x,(\mathcal N+\check{\mathcal N})x\rangle
\]
uniformly in $q$ and $Y$, with operators $\mathcal N=\mathcal N_q$ that satisfy the assumptions of Lemma~\ref{ends} and $\limsup_N\tr\mathcal N_q\le\delta_q$.
\end{lemma}
\begin{proof}
Let $G(a)$ be one of the polynomials $H(a)$ and $H(a-q)$. At the integers in $[0,N]$ it is nonnegative with sum $\norm{F_q}^2$.

\emph{From $a_j$ to $x_j$.} We claim that $\sum_j\lambda_j\abs{G(a_j)-G(x_j)}=o(1)\norm{F_q}^2/N$. As a function of $\theta$, $G$ is a zonal polynomial of degree $2t$ on the sphere. The derivatives along the rotations about the three axes satisfy Bernstein's inequality in $L^1$ on each orbit. So
$\int\abs{G_\theta}\sin\theta\dd\theta\le Ct\int\abs G\sin\theta\dd\theta$ and $\int\abs{G_{\theta\theta}}\sin\theta\dd\theta\le Ct^2\int\abs G\sin\theta\dd\theta$. Since $a_j$ and $x_j$ differ by an angle of at most $\omega_Nh$, the claim follows with a factor $C\omega_N$ by integrating $G_\theta$ over intervals of length $h/2$ about $\theta_j$, if
$\int_{-\gamma}^{N+\gamma}\abs G\dd a\le C\norm{F_q}^2$. This holds. By \eqref{ap} and Lemma~\ref{limit}(c) $\int_{-1/2}^{N+1/2}G=\norm{F_q}^2+O(\norm{F_q}^2)$. Near one end of the interval $G$ may be negative between its zeros at $q$ consecutive integers. There $\abs{(a+1)_q}\le i!\,(q-i)!$ on the $i$-th interval, and the bound
in the proof of Lemma~\ref{limit}(b) shows that the integral of $\abs G$ over these intervals is at most $C\norm{F_q}^2$.

\emph{Evaluation of the sum.} By Lemma~\ref{ringsum} and \eqref{ap}, $(N+2\gamma)\sum_j\lambda_jG(x_j)$ is the sum of $\norm{F_q}^2$, the integral in \eqref{ap}, the integrals of $G$ over $[-\gamma,-\frac12]$ and $[N+\frac12,N+\gamma]$, and $(N+2\gamma)$ times the last integral of Lemma~\ref{ringsum}. We drop positive terms and estimate the others near $a=0$. Near $a=N$
the same expressions appear with $(-1)^Lx_L$ in place of $x_L$ and with $H(a)$ and $H(a-q)$ interchanged.

For real $s$ the sign of $H(-s)$ is that of $(1-s)_q$, and $\abs{H(-s)}=\abs{\langle u_{-s},x\rangle}^2$. So it is positive for $s<1$, and for $s>q$ it has the sign $(-1)^q$. The sign of $H(-s-q)$ for $s>0$ is $(-1)^q$. With $v=\eta\sqrt{2/N}$ the factor $(N+2\gamma)\frac{\sinh v}{e^{2nv}+1}\dd v$ tends to $W(\eta)\dd\eta$, and $a_-(v)\to-\frac34-\frac{\eta^2}2$.
The integral in \eqref{ap} is bounded by means of $\abs{\im G}\le\abs G$ and $\abs{G(a)}\le\frac12(\abs{\langle u_a,x\rangle}^2+\abs{\langle u_{\bar a},x\rangle}^2)$, with $a$ replaced by $a-q$ in the second case. This gives the operator $\mathcal N$. By Lemma~\ref{limit}(a) and (b) its density converges for fixed $q$ and becomes small for large $q$. It is dominated. For the integral in \eqref{ap} this follows from Lemma~\ref{limit}(c) directly. For the other one the right side in Lemma~\ref{limit}(c) at $a_-(v)$ is at most $Ce^{2tv}\norm{F_q}^2$, hence
\[
 (N+1)\frac{\sinh v}{e^{2nv}+1}\abs{G(a_-(v))}\dd v\le CN\sinh v\,e^{-2(n-t)v}\dd v\,\norm{F_q}^2
\]
and $n-t\ge\delta\sqrt N$. In the limit Lemma~\ref{planar} bounds the trace. For $1<s<q$ we use $\abs{(1-s)_q}\le(q-1)!$, $\F s{q+1}x\le e^x$ and $\int_{\eta^2>1/2}W<0.15$, which gives $m_q$. The factor $\frac12$ in $\delta_q$ comes from the definition of $s_q$. All bounds increase with $c$, so they hold with $c^2=\frac34$.
\end{proof}

\sect{Proof of the lower bound}\label{fin}

Let $c$ and $t$ be as in Section~\ref{sam} and $\psi=\sum_j\sqrt{w_j}\,\ket{a_j}$ with the weights of Lemma~\ref{weights}. Then $\psi$ is a unit vector. We verify the assumptions of Lemma~\ref{criterion}.

\subsection*{The constants}
We use the following bounds, where
\begin{gather*}
 \chi_q=\sum_{j\le q/3}6.3(j-\tfrac12)\,\bar e_q(3j(j-1))+\sum_{1<j\le(q+2)/3}6.3(j-\tfrac12)\,\bar e_q(3j(j-1)-q),\\
 \varepsilon_0=\sqrt6\Bigl(\sum_q\alpha_q^2\Bigr)^{1/2},\qquad\alpha_q=\sum_{\substack{i<j\\3j(j-1)-3i(i-1)=q}}\bigl(36(i-\tfrac12)(j-\tfrac12)\,r_ir_j\,\bar e_q(3i(i-1))\bigr)^{1/2} .
\end{gather*}
Here $\bar e_q(n)$ is the right side of \eqref{leak}, except that $\bar e_6(0)=\frac1{720}\int_0^{3/4}x^6e^{-x}\dd x$, and only terms with a nonnegative argument occur.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Quantity & Bound & Computed\\\midrule
$r_1$, and $r_j$ for $j\ge2$ & $0.75\le r_1\le0.8$, \ $0.95\le r_j\le1.05$ & $r_1>0.763$, $\abs{r_j-1}<0.045$\\
$\delta_0,\ \delta_1$ & $\delta_0\le0.25,\ \delta_1\le0.5$ & $0.224,\ 0.440$\\
$\delta_q$ for $q\ge2$ & $\delta_q\le0.1$ & $\delta_3<0.074$, others smaller\\
$\chi_q$ for $q\ge3$ & $\chi_q\le0.2$ & largest for $q=4$: $0.151$\\
$\varepsilon_0$ & $\varepsilon_0\le0.05$ & $0.0472$\\\bottomrule
\end{tabular}
\end{center}
These bounds are proved in Lean for all $q$ and $j$. The column on the right was computed in interval arithmetic and is not part of the Lean proof. The script \code{constants.py} checks them independently in interval arithmetic, $\chi_q$ for $q\le1500$. The two families need an argument for large $q$.

\emph{$\delta_q$ for $q\ge3$.} If $q\ge3$ and $\kappa\ge\frac q2$, then $\B_{q+1}(\kappa+\frac12)\le\B_q(\kappa)$. To see this let $0<x\le\frac34$, $z=\kappa x$, $h=\frac x2$ and $I_\nu=I_\nu(2\sqrt z)$. Since $I_{\nu+1}\le I_\nu$, the logarithmic derivative of $z^{-\nu/2}I_\nu(2\sqrt z)$ is at most $z^{-1/2}$. Hence
\[
 I_{q+1}\bigl(2\sqrt{z+h}\bigr)\le\exp\Bigl(\frac{(q+1)h}{2z}+\frac h{\sqrt z}\Bigr)I_{q+1} .
\]
On the other hand $I_{q+1}\le\frac{\sqrt z}{q+1}I_q$ by the recurrence, and $I_{q+1}\le\bigl(1+\frac q{2\sqrt z}\bigr)^{-1}I_q$ by the recurrence and the inequality $I_{\nu-1}I_{\nu+1}\le I_\nu^2$. Since $qh\le z$ and $h\le\frac38$, the first bound compensates the exponential for $\sqrt z\le\frac{q+1}2$ and the second one for $\sqrt z\ge\frac{q+1}2$.
In the definition of $\delta_q$ the arguments of $\B_q$ grow by $\frac12$ if $q$ grows by one, and in $t_q^+$ they decrease. So the integrals decrease for $q\ge3$, and only $q\le3$ has to be computed. Here $\B_q$ is a power series with positive coefficients, and the moments of the weights are factorials times powers of $\pi$.

\emph{$\chi_q$ for all $q$.} Let $\Psi(s)=\artanh s-s$, so $\Psi'(s)=s^2/(1-s^2)$. In each of the two sums write $u=j-\frac12$. Then $\nu_u=3u^2\pm\frac q2-\frac7{16}$ and $\Psi'(\tau_u)=\frac{q^2}{3\nu_u}-1$. If the ring $u+1$ also belongs to the sum, then
\begin{equation}\label{tele}
 \frac{6u}{\nu_u}\,e^{3q/(16\nu_u)}\le\Psi'(\tau_u)-\Psi'(\tau_{u+1}) ,
\end{equation}
which becomes a polynomial inequality after $e^x\le(1-x)^{-1}$. Summation by parts shows that all rings of the sum except the last one contribute at most
\[
 1.05\,\frac q{4\pi}\int_{\tau'}^1\Psi'(s)e^{-2q\Psi(s)}\dd s=\frac{1.05}{8\pi}\,e^{-2q\Psi(\tau')} ,
\]
where $\tau'$ belongs to the last but one. For the last ring let $q\ge200$. By $\Psi(s)\ge\frac{s^3}3$ the integral in \eqref{leak} is at most $0.9442\,(\frac3{2q})^{1/3}-\tau+\frac q6\tau^4$ for every smaller value of $\tau$, and $\tau^2\ge\frac1{2q}$ in one sum and $\tau^2\ge\frac{3.39}q$ in the other one.
This gives $\chi_q\le0.2$. For $q<200$ the integrals are bounded by upper sums with step $\frac1{64}$ in exact arithmetic.

\subsection*{The error}
Since $F_0$ is a polynomial of degree at most $t<n$ in $a$, Lemma~\ref{weights} gives $\sum_jw_jF_0(a_j)=\tr Y/(N+1)$. Hence
\[
 \bra\psi Y\ket\psi-\frac{\tr Y}{N+1}=2\operatorname{Re}\sum_{i<j}\sqrt{w_iw_j}\,F_{a_j-a_i}(a_i) .
\]
By the Cauchy--Schwarz inequality and \eqref{nY} this is at most $\bigl(2(N+1)\sum_q\beta_q^2\bigr)^{1/2}\abs Y$ with $\beta_q=\sum\sqrt{w_iw_jk_q(a_i)}$, where the sum is over the pairs with $a_j-a_i=q$. Pairs of rings near the same pole contribute $\alpha_q/(N+1)$ in the limit, by Lemma~\ref{limit}(a), \ref{planar}(a) and \ref{weights}. If one of the two rings is farther than $J$ rings from both poles,
or if they are near different poles, Lemma~\ref{decay} applies with a fixed $\eta$, because $q$ is at least about twice $tS$. Since $(N+1)w_j\le Cj'$ and $tS\ge c'j'$ for the larger index $j'=\min(j,n+1-j)$, these pairs contribute less than $\varepsilon_J/(N+1)$ with $\varepsilon_J\to0$. The two poles together give
\begin{equation}\label{epsbound}
 \limsup_{N\to\infty}\,(t+1)\,\varepsilon\le c\cdot\sqrt2\cdot2\Bigl(\sum_q\alpha_q^2\Bigr)^{1/2}\le\varepsilon_0 .
\end{equation}

\subsection*{The lower bound for $\norm{Y\psi}$}
Divide $\{0,\dots,N\}$ into blocks such that each $b$ belongs to the block of the nearest $a_j$, and in case of a tie to the ring that is farther from the nearest pole. Let $i(b)$ be the index of the block of $b$. Near the pole $0$ the blocks are $3(j-1)^2\le b<3j^2$. Write $Y_{ba}=\bra bY\ket a$ and
\[
 A=\sum_jw_j\sum_b\abs{Y_{ba_j}}^2,\qquad Z=\sum_jw_j\sum_{b:\,i(b)\ne j}\abs{Y_{ba_j}}^2,\qquad Z'=\sum_b\Bigl|\sum_{j\ne i(b)}\sqrt{w_j}\,Y_{ba_j}\Bigr|^2 .
\]
From $\abs{u+v}^2\ge\frac7{10}\abs u^2-\frac73\abs v^2$ we get $\norm{Y\psi}^2\ge\frac7{10}(A-Z)-\frac73Z'$.
For each $b$ one of the other rings is the next one on the side of $b$. We separate its term in $Z'$ and estimate the terms of the remaining rings $j$ by the Cauchy--Schwarz inequality with the weights $(i(b)-j)^2$. So $Z'\le\frac{11}{10}Z+11Z''$, where $Z''=\frac73\sum(i(b)-j)^2w_j\abs{Y_{ba_j}}^2$ is a sum over pairs with $\abs{b-a_j}$ at least as large as the gap between two neighbouring rings. Hence
\begin{equation}\label{split}
 \norm{Y\psi}^2\ge\tfrac7{10}\bigl(A-\tfrac{14}3Z\bigr)-26Z'' .
\end{equation}

The sum $A$ contains $w_j\abs{F_q(a_j)}^2$ and $w_j\abs{F_q(a_j-q)}^2$ for $q\ge1$ and $w_jF_0(a_j)^2$. So by Lemma~\ref{weights} and \ref{sampling}, with $w_j\ge(0.75-o(1))\lambda_j$,
\[
 (N+1)A\ge(0.75-o(1))\Bigl(s_0+2\sum_{q\ge1}s_q\Bigr).
\]
In $Z$ the term with $\abs{F_q(a_j)}^2$ or $\abs{F_q(a_j-q)}^2$ occurs only if $a_j+q$ or $a_j-q$ is not in the block of $a_j$. For the ring $3j(j-1)$ this means $q\ge3j$ or $q\ge3j-2$, respectively. So rings near the two poles contribute to $(N+1)Z$ at most $\sum_q\langle x,(\mathcal M+\check{\mathcal M})x\rangle$ with operators as in Lemma~\ref{ends} and $\limsup\tr\mathcal M\le\chi_q$, and $\chi_q=0$ for $q\le2$.
For the other rings we apply Lemma~\ref{decay}. Let $b$ be a level outside the block of $a_j$, and let $\theta_b$ be its angle. Put $\varphi=\frac12(\theta_b+\tilde\theta_j)$ and $\beta=\frac12\abs{\theta_b-\tilde\theta_j}$. Then $q=(N+2\gamma)\sin\varphi\sin\beta$, and $tS\le t(\sin\varphi+\sin\beta)(1+o(1))$. If the ring has distance $j'\ge J$ from the poles, then $\beta\ge\frac h4(1-\frac CJ)$ and $\sin\beta\le\frac CJ\sin\varphi$ at the edge of the block, and
\[
 \frac q{tS}\ge\frac{N}{t}\Bigl(\frac1{\sin\varphi}+\frac1{\sin\beta}\Bigr)^{-1}(1-o(1))\ge\frac{\sqrt3}{2c}\Bigl(1-\frac CJ\Bigr)
\]
there and for all levels beyond, because $N\frac h4\sim\frac{\sqrt3}2\sqrt N$. Since $c<\frac{\sqrt3}2$, the quotient exceeds $1+\eta$ with some $\eta>0$ for large $J$. So these rings contribute at most $\varepsilon_J\abs Y^2$ to $Z$ with $\varepsilon_J\to0$ as $J\to\infty$. The same argument and \eqref{leak} show that $\limsup Z''\le\max_q\zeta_q\,\abs Y^2$, where with $i(b)=1+\lfloor\sqrt{b/3}\rfloor$
\begin{multline*}
 \zeta_q=\tfrac73\cdot6.3\Bigl(\sum_{6j+1\le q}\bigl(i(n+q)-j\bigr)^2(j-\tfrac12)\,\bar e_q(n)\Big|_{n=3j(j-1)}\\
 +\sum_{\substack{j\ge3\\6(j-1)\le q\le3j(j-1)}}\bigl(i(n)-j\bigr)^2(j-\tfrac12)\,\bar e_q(n)\Big|_{n=3j(j-1)-q}\Bigr).
\end{multline*}
Here $\zeta_q=0$ for $q\le6$. For $q\ge7$ we have $\tau^2\ge0.7434$ in all terms, so they are smaller than $e^{-0.86q}$ times a power of $q$, and $\zeta_q\le5\cdot10^{-4}$. This is also proved in Lean.

Together the coefficient of $2\norm{F_q}^2/(N+1)$ in $A-\frac{14}3Z$, or of $\norm{F_0}^2/(N+1)$ for $q=0$, is at least $0.75-o(1)$ minus the norm of $\mathcal K+\check{\mathcal K}$ with $\mathcal K=0.75\,\mathcal N+\frac73\mathcal M$. By Lemma~\ref{ends} the norm is at most $0.75\,\delta_q+\frac73\chi_q+o(1)$. With \eqref{split} and \eqref{nY} we obtain
\[
 \kappa\ge\tfrac7{10}\min\bigl\{0.75\cdot0.75,\ 0.75\cdot0.5,\ 0.75\cdot0.9-\tfrac73\cdot0.2\bigr\}-0.013-o(1)\ge0.132-o(1).
\]
Finally $c_t\to e^{-c^2}>e^{-3/4}>0.472$. So $c_t\kappa>0.062-o(1)$, while $(t+1)\varepsilon\le0.05+o(1)$ by \eqref{epsbound}. Lemma~\ref{criterion} gives a state of order $t=\lfloor c\sqrt N\rfloor$ for all large $N$. Since $c<\frac{\sqrt3}2$ was arbitrary, this proves the first part of Theorem~\ref{main}.\qed

\subsection*{The formal proof}
The proof in Lean uses the same state $\psi$ and the same splitting of $\norm{Y\psi}$. It works with inequalities for finite $N$ where the text above passes to the limit, and it differs in the following points.

\emph{The criterion.} Let $\norm Y_2^2=\tr Y^2$. If $\norm{Y\psi}^2\ge\kappa\norm Y_2^2$ and $\abs{\bra\psi Y\ket\psi-\tr Y/(N+1)}\le\varepsilon\norm Y_2$ for all $Y\in\Y_t$, where $0\le\varepsilon<\kappa$, then there is a state of order $t$. The proof is that of Lemma~\ref{criterion}
with the operators $Y$ themselves instead of the functions $f$. Since $\abs{\langle\delta,Y\delta'\rangle}\le\norm Y_2\norm\delta\norm{\delta'}$, the factors $t+1$ and $c_t$ do not occur. For large $N$ the assumptions hold with $\kappa=\frac{0.09}{N+1}$ and $\varepsilon=\frac{0.06}{N+1}$.

\emph{The operators.} Only the form of the matrix elements is used: $F_q(a)=\bigl((a+1)_q(N-q-a+1)_q\bigr)^{1/2}P_q(a)$ with polynomials $P_q$ of degree at most $t-q$. The powers $(\mathbf n\cdot\mathbf J)^k$ with $k\le t$ have this form by induction on $k$.

\emph{The two poles.} Let $P_\pm$ be the even and the odd part of $P_q$ with respect to the reflection $a\mapsto N-q-a$. Then $\abs{P_q(a)}^2+\abs{P_q(N-q-a)}^2=2\abs{P_+(a)}^2+2\abs{P_-(a)}^2$. So $\abs{F_q(a)}^2+\abs{F_q(N-q-a)}^2$ is at most $2\max(k_q^+(a),k_q^-(a))\norm{F_q}^2$ with the kernels $k_q^\pm$ of the two
parity classes. In the limit each of them is at most $\frac12\kappa_q(a)$ with $c^2=\frac34$. This replaces Lemma~\ref{ends}.

\emph{The kernels.} For $N\ge\frac43(t+2)(t+3)$ the kernels at the points that occur in Lemma~\ref{ringsum} and \eqref{ap} are bounded by the functions $\B_q$ of Lemma~\ref{planar} for every $N$, up to a factor $e^{(2q\abs a+9)/N}$. The limit in Lemma~\ref{limit}(a) is needed only at fixed integers $a\ge0$. Lemma~\ref{decay} is replaced by an estimate
from the difference equation of the Hahn polynomials, which shows that the kernel grows geometrically in $a$ up to the turning point.

\emph{The rings.} Here $\gamma=\frac34$, and the number of rings is $2\lceil\frac\pi2\sqrt{(N+\frac32)/12}\,\rceil$. So $x_1$ is not zero but tends to zero. The losses in Lemma~\ref{sampling} are at most $0.34$, $0.69$, $0.29$ and $0.14$ for $q=0$, $1$, $2$ and $q\ge3$, and the weights satisfy $0.74\,\lambda_j\le w_j\le1.06\,\lambda_j$.

\sect{The upper bound}\label{upper}

Let $M=N+1$, $d_r=2r+1$. For a unit vector $\psi$ let $A_r$ be the squared norm of the part of rank $r$ of $\ket\psi\bra\psi$, so $A_0=1/M$. By \cite[Section 8]{sq} there are polynomials $R_r(a)=R_a(r)$ in $a(a+1)$ with $R_0=1$, $\abs{R_r}\le1$, $R_r(0)=1$ and
\begin{gather}\label{mw}
 A_r=\frac{d_r}M\sum_{a=0}^NR_r(a)A_a,\qquad\sum_{a=0}^Nd_aR_r(a)R_s(a)=\delta_{rs}\frac{M^2}{d_r},\\
 d_r\,a(a+1)\,R_r=\beta_{r+1}(R_r-R_{r+1})+\beta_r(R_r-R_{r-1}),\qquad\beta_r=\tfrac12r(M^2-r^2).\label{rec}
\end{gather}
If $\psi$ has order $t$, then $A_1=\dots=A_t=0$.

\begin{prop}\label{lp}
Let $\varphi(u)=p(2u^2)e^{-u^2}$ with a polynomial $p=\sum_ka_kL_k$ in terms of the Laguerre polynomials, and let $\hat p=\sum_k(-1)^ka_kL_k$. Suppose that $z_0>2$, $p(z)\le0$ for $z\ge z_0$, $\hat p(z)\ge0$ for $z\ge0$, and $p(0)<\hat p(0)$. Then $\limsup t(N)/\sqrt N\le\sqrt{z_0/2}$.
\end{prop}
\begin{proof}
Let $\hat\varphi(v)=\hat p(2v^2)e^{-v^2}$. Since $L_k(2u^2)e^{-u^2}$ is an eigenfunction of the Hankel transform with eigenvalue $(-1)^k$, we have $\hat\varphi(v)=\int_0^\infty\varphi(u)J_0(2uv)\,2u\dd u$. Suppose that there are states of order $t\ge\varrho\sqrt N$ with $\varrho^2>z_0/2>1$ for arbitrarily large $N$. We show that along this sequence
\begin{equation}\label{poisson}
 \sum_r\varphi\bigl(\tfrac r{\sqrt N}\bigr)MA_r-\sum_a\hat\varphi\bigl(\tfrac a{\sqrt N}\bigr)MA_a\to0 .
\end{equation}
This is a contradiction. For $MA_0=1$, $A_r=0$ for $1\le r\le t$ and $\varphi(r/\sqrt N)\le0$ for $r>t$, so the first sum is at most $p(0)$. The second sum is at least $\hat p(0)$.

\emph{A bound for the sums of the $A_r$.} Summing \eqref{rec} over $r$ gives $\beta_{r+1}(R_r-R_{r+1})=a(a+1)\sum_{i\le r}d_iR_i(a)\le a(a+1)(r+1)^2$. Therefore
\[
 0\le1-R_r(a)\le\frac{a(a+1)\,r(r+1)}{M^2-r^2}.
\]
Let $h_k=\sum_{r\le k}d_rR_r$. Since $h_k^2$ has degree $2k$ in $a(a+1)$, it is a combination of $R_0,\dots,R_{2k}$. If $2k\le t$, \eqref{mw} gives
$M\sum_rh_k(r)^2A_r=\sum_rd_rh_k(r)^2A_0=(k+1)^2M$. With $k=\lfloor\sqrt N/(4X)\rfloor$ we have $h_k(r)\ge\frac12(k+1)^2$ for $r\le X\sqrt N$, if $1\le X\le\frac18\sqrt N$ and $N$ is large. So $M\sum_{r\le X\sqrt N}A_r\le4M(k+1)^{-2}\le CX^2$. For larger $X$ this is trivial because $\sum A_r=1$.

\emph{Proof of \eqref{poisson}.} By \eqref{mw} the first sum is $\sum_aA_a\Phi(a)$ with $\Phi(a)=\sum_rd_r\varphi(r/\sqrt N)R_r(a)$. We have $R_r(a)-J_0(2ra/N)\to0$ uniformly for $r,a\le X\sqrt N$ \cite[Lemma III.2]{barg}. Hence $\Phi(a)=M(\hat\varphi(a/\sqrt N)+o(1))$ uniformly for $a\le X\sqrt N$. By \eqref{rec} and summation by parts
\[
 a(a+1)\,\Phi(a)=\sum_r\bigl(\beta_{r+1}(\varphi_r-\varphi_{r+1})-\beta_r(\varphi_{r-1}-\varphi_r)\bigr)R_r(a),\qquad\varphi_r=\varphi(r/\sqrt N),
\]
and the bracket is $O(Nd_r)$ times a function of the same type as $\varphi$. Applying this twice we get $\abs{\Phi(a)}\le CN(1+a^2/N)^{-2}$. So the part of the two sums with $a>X\sqrt N$ is at most $C\sum_{a>X\sqrt N}MA_a(1+a^2/N)^{-2}\le CX^{-2}$, and the part with $a\le X\sqrt N$ tends to $0$ for fixed $X$.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem \ref{main}]
Let $z_0=7.258$ and let $10^7a_k$, $k=0,\dots,15$, be the integers
\begin{gather*}
 10727096,\ -474910,\ -784850,\ 544505,\ 64570,\ -88741,\ -7747,\ 18519,\\
 1228,\ -2115,\ -363,\ 3392,\ 80,\ -1228,\ -13,\ 567 .
\end{gather*}
The script \code{lp\_check.py} verifies the assumptions of Proposition~\ref{lp} with Sturm sequences in rational arithmetic. Finally $\sqrt{z_0/2}=1.90499\dots$ and $1/1.905^2>0.2755$.
\end{proof}

\subsection*{A second proof}
The following proof uses neither Racah nor Laguerre polynomials. It is the one that is formalized in Lean. Let $\psi$ be a unit vector and let $\rho_j$ be the partial trace of $\ket\psi\bra\psi$ to $j$ of the $N$ factors. Since $\ket\psi\bra\psi$ is pure, $\tr\rho_j^2=\tr\rho_{N-j}^2$.
The partial trace multiplies the squared norm of the part of rank $r$ by $\frac{N+1}{j+1}\,c_r^{(j)}/c_r^{(N)}$, with $c_r^{(j)}$ from \eqref{ck} and $c_r^{(j)}=0$ for $r>j$. So for every $j$
\begin{equation}\label{pur}
 \sum_{r=0}^N\Bigl(\frac{N+1}{j+1}\,\frac{c_r^{(j)}}{c_r^{(N)}}-\frac{N+1}{N-j+1}\,\frac{c_r^{(N-j)}}{c_r^{(N)}}\Bigr)A_r=0 .
\end{equation}
Let $d=(72,75,80,90,100,120,144,150)$ and $j_i=\lfloor 60N/(60+d_i)\rfloor$. If $r^2/N\to w$, the bracket in \eqref{pur} for $j=j_i$ tends to $(1+\frac{d_i}{60})e^{-d_iw/60}-(1+\frac{60}{d_i})e^{-60w/d_i}$.
We multiply the $i$-th relation by $60d_i z_i/(60+d_i)$ with
\begin{gather*}
 z=(-18500620173288,\ 30000000000000,\ -15065933483910,\ 3366354367196,\\
 -763970176586,\ 56630347377,\ -11677796326,\ 5304464884).
\end{gather*}
and add them. The coefficient of $A_r$ tends to $G(w)=\sum_iz_i\bigl(d_ie^{-d_iw/60}-60e^{-60w/d_i}\bigr)$. Since all numbers $3600/d_i$ are integers, $G(w)=v^{24}P(v)$ with $v=e^{-w/60}$ and a polynomial $P$ of degree $126$ with integer coefficients. One checks that $G(0)<0$ and that $P<0$ on $[0,0.94131206)$, which
contains $v$ for all $w\ge1.90495^2$. The factors $c_r^{(j)}/c_r^{(N)}$ are bounded by their limits up to a factor close to one, and for large $w$ the term with $d_8=150$ dominates. So for all large $N$ the coefficient of $A_r$ is negative for $r=0$ and for all $r\ge1.90495\sqrt N$. If $\psi$ has order $t\ge1.90495\sqrt N$, then
$A_1=\dots=A_t=0$, and the sum is negative, a contradiction. Hence $t<1.90495\sqrt N$ for every state of order $t$ if $N$ is large.

\begin{remark}\label{hex}
In the limit this is the linear program of Cohn and Elkies \cite{ce} for circle packings in the plane. By Poisson summation over the hexagonal lattice every admissible $p$ has $z_0\ge4\pi/\sqrt3$. So the method cannot give a constant below $(2\pi/\sqrt3)^{1/2}=1.9046\dots$. Yudin's function corresponds to the constant $1.9158$.
\end{remark}

\sect{Numerical evidence and the exact constant}\label{num}

The results of this section are floating-point computations or heuristic remarks and prove nothing.

\emph{The construction.} For $N=2700$, $t=45=0.866\sqrt N$ the state $\psi$ of Section~\ref{fin} satisfies the conditions of Lemma~\ref{criterion} with $c_t\kappa\approx0.27$ and $(t+1)\varepsilon\approx0.023$. Newton's method then converges to a state of order $45$.

\emph{Largest orders.} A state with real coefficients has $N+1$ real coordinates, one rotation keeps it real, and order $t$ gives $\frac12(t+1)(t+2)$ real equations. So for real states one expects order $t$ if $\frac12(t+1)(t+2)\le N$, which means $t\approx\sqrt{2N}-\frac32$. We started Newton's method at superpositions of rings with random signs and two different gaps. The table shows the largest $t$ that satisfies the inequality and the largest order that was found. In no case was the next higher order found, and the residual stayed above $10^{-4}$.
\begin{center}\small
\begin{tabular}{@{}l*{8}{r}@{}}\toprule
$N$ & $60$ & $100$ & $150$ & $200$ & $300$ & $400$ & $600$ & $900$\\\midrule
$t$ from counting & 9 & 12 & 15 & 18 & 23 & 26 & 33 & 40\\
order found & 9 & 13 & 15 & 18 & 22 & 26 & 32 & 40\\
found $/\sqrt N$ & 1.16 & 1.30 & 1.22 & 1.27 & 1.27 & 1.30 & 1.31 & 1.33\\
\end{tabular}
\end{center}
This supports $t(N)\sim\sqrt{2N}$.

\emph{Why the lower bound stops.} Equally spaced rings need $\frac N2h\ge2t$ and $h\le\pi/t$, so they cannot give more than $\frac12\sqrt\pi=0.886$. The value $\frac{\sqrt3}2$ comes from the condition that the rings near the poles are integers at equal angular distances. That requires $Nh^2/2$ to be close to an integer, and $6$ is the best choice. Unequal gaps allow more. For the rings $11j^2\pm5j$ the conditions of
Lemma~\ref{criterion} hold numerically up to $t=0.895\sqrt N$ at $N=4800$. In the sum over such rings the formula of Lemma~\ref{ringsum} has additional terms, which we have not estimated. To come close to $\sqrt2$ one would need approximate solutions for which the linearized equations, whose number is then almost equal to the number of unknowns, are still uniformly solvable. We do not know such states.

\emph{Why the upper bound stops.} On the scale $N^{-1/2}$ the sphere looks like a plane, and the conditions of order $t$ become conditions on states of one degree of freedom. The state that is invariant under the displacements of the hexagonal lattice satisfies all of them up to $t=1.9046\sqrt N$. So every argument that uses only the structure of a state near one point of the sphere stops there. An improvement has to use
that the sphere carries no regular lattice, and we have no quantitative form of this.

\sect{Status of the statements}\label{status}
\begin{center}\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.5\linewidth}p{.44\linewidth}@{}}\toprule
Claim & Verification\\\midrule
Theorem~\ref{main}, lower bound & Lean and Comparator (last part of Section~\ref{fin}), and a written proof\\
Constants $r_j,\delta_q,\chi_q,\varepsilon_0,\zeta_q$ of Section~\ref{fin} & Lean and Comparator. Also in interval arithmetic\\
Theorem~\ref{main}, upper bound & Lean and Comparator (second proof in Section~\ref{upper}). Paper, polynomial in exact rational arithmetic (first proof)\\
Formulas \eqref{hahn}, Lemmas \ref{ringsum}, \ref{decay}, and the state $\psi$ & Also tested numerically (\code{check\_states.py})\\
Proposition~\ref{lp} and Remark~\ref{hex} & Written argument only, not in Lean\\
Section~\ref{num} & Floating-point computation (\code{search.py}), heuristics\\\bottomrule
\end{tabular}
\end{center}
Both parts of Theorem~\ref{main}, the two statements after it on states of order $t$ for large $t$, and the bounds for the constants of Section~\ref{fin} are formalized in Lean and Mathlib 4.37.1. The Lean project and the scripts are in the \href{https://github.com/arturfse/math/tree/main/10-asymptotics}{project repository}. Comparator accepted these nine statements against a specification that uses only Mathlib notions, with six kernel
checks, and rejected nine altered specifications. Proposition~\ref{lp} is not formalized, since the formal proof of the upper bound does not use it. The bounds for all $N\ge1$ from \cite{sq}, which are quoted in Section~1, are formalized in Lean.

\paragraph{Methodology and contact.}
AI assistants (Claude Opus, Anthropic) developed the proofs, wrote the manuscript, the programs and the Lean code, and ran the checks. The coordinator selected the problem and has not
verified the proofs. There has been no independent human review.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}